\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[letterpaper,textwidth=6.2in,textheight=9.03in,centering,headsep=16pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
pdftitle={A uniform sixth moment for the periodic Airy extension operator},
pdfauthor={Huimin Zheng},pdfsubject={Discrete Fourier restriction and cubic exponential sums}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{inputthm}[theorem]{Arithmetic input}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\dd}{\mathrm d}
\newcommand{\e}{\mathrm e}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wt}{\mathcal E}
\title[A uniform sixth moment for periodic Airy]{A uniform sixth moment for the periodic~Airy~extension~operator}
\author{Huimin Zheng}
\date{}
\begin{document}
\begin{abstract}
Using the uniform Bombieri--Lang theorem of Alp\"oge, Anonymous and
Claude, we show that the integer frequencies $(n,n^3)$ form a
$\Lambda(6)$ set. This gives the case $p=6$ of the discrete
restriction conjecture of Hughes and Wooley, with no loss in the
size of the frequency interval. The proof counts four cyclically
linked copies of the sixth moment equations. Two projections of
this configuration have bounded arithmetic fibers off a fixed
exceptional set. An estimate for pairs of double covers of the line
controls the contribution from that set. The argument applies to
arbitrary finite supports in fields of bounded degree over purely
transcendental extensions of the rationals.
\end{abstract}
\maketitle
\section{The estimate}

Let $\T=\mathbb R/\Z$ carry probability Haar measure, and write
$\e(t)=\exp(2\pi i t)$.

\begin{theorem}\label{main}
There is an absolute constant $C$ such that every finitely supported
complex sequence $a$ on $\Z$ satisfies
\begin{equation}\label{six}
 \int_{\T^2}\left|\sum_{n\in\Z} a_n\,\e(nx+n^3t)\right|^6
       \dd x\,\dd t\ \le\ C\left(\sum_{n\in\Z}|a_n|^2\right)^3 .
\end{equation}
\end{theorem}

For $|n|\le N$, Bourgain \cite[(8.37)]{Bou} obtained the corresponding
norm estimate with a factor $O_\eps(N^\eps)$.
Theorem~\ref{main} gives the case $p=6$ of Hughes and Wooley
\cite[Conjecture 1.1]{HW} and, by duality, of Hu and Li
\cite[(1-2)]{HL}. On the probability torus it also gives $1\le p<6$.
The scaling threshold is $p=8$. For recent work around that exponent
see \cite{LW,Mal}. Our argument does not give $6<p\le8$.
Davidson and Wooley \cite[Theorem 1.5]{DW} obtain a weighted
estimate for systems of powers under weak Bombieri--Lang.
For exponents $(1,3)$ at the sixth moment their bound retains
a factor $N^\eps$. Their lossless result in \cite[Corollary 5.5]{DW}
concerns a single power.

Fix an integer $D\ge1$. Throughout, $F\subset\C$ is a field with
$[F:\Q(T)]\le D$ for some algebraically independent $T\subset F$.
Put $\Phi(u)=(u,u^3)$.

\begin{theorem}\label{field}
For every finitely supported $a:F\to\C$ one has
\begin{equation}\label{three}
 \sum_{\lambda\in F^2}
 \left|\sum_{\substack{u,v,w\in F\\
 \Phi(u)+\Phi(v)+\Phi(w)=\lambda}} a_u a_v a_w\right|^2
 \ll_D \left(\sum_{u\in F}|a_u|^2\right)^3 .
\end{equation}
\end{theorem}

Orthogonality with $F=\Q$ gives Theorem~\ref{main}.
The diagonal terms already have the order of the right hand side
for nonnegative weights. Individual multiplicities can be arbitrarily
large. Indeed, by Moreland and Zieve \cite[Proposition 1.11]{MZ},
there are infinitely many positive rational triples with sum $6$
and sum of cubes $36$. Their condition holds for $(1,2,3)$, since
the three absolute values of $(u+v)(u-v)^3$ for distinct pairs are
$3,5,32$. Clearing denominators in any finite collection gives
positive integer examples with a common target.

\smallskip
\noindent\textit{Idea of the proof.}
A pair of entries in a sextuple leaves a surface of completions.
The weighted sum over this surface defines a matrix. A bound on its
entries comes from the genus of a curve associated with two slices
of the surface. We then study the trace of the fourth power of the
matrix. Fixing eight of the sixteen weighted entries leaves four
square roots over four variables. We construct differential forms on
this cover that extend across every divisor, including those at which
neighboring variables have cancelling leading terms. This gives a
single exceptional polynomial for varying choices of the eight
entries. The trace has a fourth-power lower bound in the optimal
moment constant, whereas the exceptional configurations cost at
most its third power.

\section{Arithmetic input}
We specify the arithmetic input to separate it from the geometric
and counting arguments. A positive-dimensional irreducible complex
variety $Z$ has property (T) if on a smooth projective birational
model $V$ there is a nonzero regular section $\eta$ of $K_V^{\otimes m}$
for some $m\ge1$, together with a transcendence basis $v_1,\ldots,v_q$
of $\C(V)$ over $\C$, such that all $v_i\eta$ are regular.

\begin{inputthm}[A consequence of {\cite{AAC}}]\label{lang}
Let $N,D\le \sigma$. If $X\subset\A^N_\C$ is cut out by polynomials
of degree at most $\sigma$, then $X\cap F^N$ is covered by at most
$B(\sigma)$ irreducible closed subvarieties $Z\subset X$.
Each is cut out in $\A^N$ in degree at most $B(\sigma)$.
No positive-dimensional member of the cover has property (T).
\end{inputthm}

\begin{proof}[Explanation of the input]
Use the \texttt{Lang} clause of
\texttt{Statements/UniformBombieriLang.lean}, Project 04,
lines 86--92. This is the second clause
of \texttt{UniformBombieriLang.Statement}, proved by
\texttt{w823025.w765667} in \texttt{UniformBombieriLangProved.lean}, lines 18--22.
Its coefficient field can be $\C$ and the field of the
points can be $F$. The bound is $\operatorname{ack}(23,\sigma+1)$.
The predicates \texttt{Irred}, \texttt{CutOutInWeight} and
\texttt{points} give the stated conventions for the cover.
To see the last assertion, suppose that (T) holds. Write
\[
 \eta=g(\dd v_1\wedge\cdots\wedge\dd v_q)^{\otimes m}
 \quad\text{and choose derivations }D_i\text{ with }D_i v_j=\delta_{ij}.
\]
These derivations exist by separability. Every discrete valuation
ring of $\C(V)$ containing $\C$ has a center on $V$ by properness.
At that center choose local functions $b_1,\ldots,b_q$ whose
differentials give a local basis of the cotangent bundle.
This works even for a nonclosed center, since differentials of
local functions generate the stalk. Regularity
expresses $g$ and each $gv_i$ as $\det(D_i b_j)^m$ times an element
of the local ring. This gives \texttt{Regular} for every such
valuation, hence \texttt{GeneralType} in lines 42--48.
In \texttt{Dominates} (lines 69--72) use $e=N$, the generic point
of $Z$, the $N$ coordinate polynomials and denominator $1$.
They generate $W=\C(Z)$ over $\C$, and evaluation has kernel
the ideal of $Z$. Since $\dim Z>0$, this field is nonconstant.
This contradicts the last clause of \texttt{Lang}.
The verification report \cite{MIT} concerns the source theorem.
\end{proof}

In particular an irreducible affine curve cut out in bounded degree
in a fixed ambient space has $O_D(1)$ points over $F$ if its smooth
projective model has genus at least two. Here and below bounds can
also depend on the indicated degree and dimension bounds.
Indeed, the ratio of two independent regular differentials gives
a transcendence basis, establishing (T). Only points can then occur
in the cover, even if the affine curve is singular.

\section{A matrix and its entry bound}

Call a sextuple $(r_1,\ldots,r_6)$ a solution if
$\sum_{j=1}^6\Phi(r_j)=0$. Call it admissible if in addition
$r_i+r_j\ne0$ whenever $i\ne j$. Repetitions are allowed subject
to this condition. Given a nonempty finite set $S_0=-S_0\subset F$,
let $E(S_0)$ be the maximum of
\[
  \wt(w)=\sum_{\text{solutions in } S_0^6}\ \prod_{j=1}^6 w_{r_j}
\]
over even nonnegative $w$ with $\sum_{u\in S_0}w_u^2=1$.
It suffices to bound $E(S_0)$ independently of $S_0$. Indeed for
$a\ne0$ take $S_0=\supp(a)\cup(-\supp(a))$ and
$b_u=(|a_u|^2+|a_{-u}|^2)^{1/2}$. Expanding \eqref{three} and
reversing three signs bounds the left side by
$\wt(b)\le E(S_0)\|b\|_2^6=8E(S_0)\|a\|_2^6$.
Choose a maximizer $w$ by compactness. For $S=\supp(w)$ we have
$E=E(S_0)=E(S)$ by zero extension. Work on $S$ from now on.

For $u,v\in S$ let $h_{uv}=\min(w_u,w_v)$. Define a real symmetric
matrix $H$ by
\begin{equation}\label{entry}
 H_{uv}=\sum w_a w_b w_c w_d ,
\end{equation}
where the sum runs over admissible $(u,v,a,b,c,d)$ with all four
displayed weights at most $h_{uv}$.

\begin{lemma}\label{lower}
We have $Hw\le Ew$ entrywise and $15w^{\mathsf T}Hw\ge E-15$.
In particular, for $E\ge30$,
\[
          (E/30)^4 \le \tr(H^4).
\]
\end{lemma}
\begin{proof}
Let $T_u$ be the sum of products of the last five weights with the
first entry fixed at $u$ over all solutions. The gradient of $\wt$
is $6T$, and $T$ is even. Lagrange multipliers in the even subspace,
using strict positivity on the reduced support and $w^{\mathsf T}T=E$,
give $T=Ew$. Deleting terms gives the first inequality.

In a solution containing an opposite pair, the remaining four
entries have zero sum and zero sum of cubes. They split into two
opposite pairs by the identity
\[
 (a+b+c)^3-a^3-b^3-c^3=3(a+b)(b+c)(c+a).
\]
Each of the fifteen possible pairings contributes at most one. In each
admissible solution we can select two positions of largest weight,
including ties. Summing over all fifteen choices of a pair of
positions counts every such solution at least once. By permutation
symmetry each choice contributes $w^{\mathsf T}Hw$. Finally
$\tr(H^4)\ge(w^{\mathsf T}Hw)^4$ by the spectral theorem.
\end{proof}

\begin{lemma}\label{cap}
Uniformly in $u,v$ one has $H_{uv}\ll_D h_{uv}$.
\end{lemma}
\begin{proof}
Write $s=-u-v$, $t=-u^3-v^3$, $h=h_{uv}$. If $s=0$ then $H_{uv}=0$ by admissibility, so assume $s\ne0$.
Any two of the four remaining entries determine the other two in
at most two ways. Indeed their sum $L$ is nonzero by admissibility,
and their cube sum $K$ determines their product $(L^3-K)/(3L)$.

On two copies of $S$ form the simple bipartite graph of pairs $(a,b)$
occurring in \eqref{entry}. Write $N(a)$ for the neighborhood of $a$.
Set $A=s-a$ and $B=t-a^3$. For each neighbor $b$ we have
\begin{align*}
 ((A-b)(c-d))^2
 &= f_a(b),\\
 f_a(Y)&=\tfrac13(A-Y)\big(4(B-Y^3)-(A-Y)^3\big)\\
 &=Y^4-2A^2Y^2+\tfrac43(A^3-B)Y+\tfrac13(4AB-A^4).
\end{align*}
The derivative of the cubic factor is $3(A-3Y)(A+Y)$.
Thus $f_a$ has a multiple root only if $B=A^3$ or $9B=A^3$.
The first is impossible for a vertex with neighbors, since
$B-A^3=-3s(a+u)(a+v)$. The second excludes at most three values
of $a$, by its nonzero cubic term. Among the remaining nonisolated
vertices, identical branch sets imply identical monic quartics.
The coefficient of $Y^2$ then forces $a'=a$ or $a'=2s-a$.

For two squarefree quartics with different branch sets consider
\[
             Z^2=f_a(Y),\qquad {Z'}^2=f_{a'}(Y).
\]
Their square classes are independent in $\C(Y)^\times/\C(Y)^{\times2}$.
The coordinate ring is free of rank four over $\C[Y]$ and its generic
fiber is a field. Thus the affine curve is integral. On its smooth
projective model the map to the $Y$-line has degree four and is
branched at the union of the two root sets, of size $r\ge5$. There
is no ramification at infinity. At each branch value the ramification
index is two, even at a shared root, since every unit in the completed
local ring of the base is a square. Riemann--Hurwitz gives
$2g-2=-8+2r$, so $g\ge2$. Each common neighbor gives an $F$-point
on the affine curve. Section~2 bounds their number by $O_D(1)$.

Put $\mu_a=w_a^2\mathbf{1}_{w_a\le h}$. This measure has mass at most
one and atoms at most $h^2$. Cauchy--Schwarz in the second variable
gives
\[
 \left(\sum_{a\in S}\sum_{b\in N(a)}\mu_a\mu_b\right)^2
 \le \sum_{a,a'} \mu_a\mu_{a'}\,\mu(N(a)\cap N(a'))\ll_D h^2 .
\]
Indeed, pairs involving one of the at most three exceptional vertices
and pairs on the two exceptional lines have total product mass
$O(h^2)$. Elsewhere the intersection has mass $O_D(h^2)$.
Finally $w_aw_bw_cw_d\le(\mu_a\mu_b+\mu_c\mu_d)/2$ on the tuples
counted. Interchanging the two pairs and using the multiplicity
bound of two proves the lemma.
\end{proof}

\section{The four-cycle}

Use indices modulo four. Write $x=(x_i)_{i=1}^4$,
$A=((a_i,b_i))_{i=1}^4$ and $B=((c_i,d_i))_{i=1}^4$.
A configuration is given by four equations in pairs of coordinates,
\begin{equation}\label{cycles}
 \Phi(x_i)+\Phi(x_{i+1})+\Phi(a_i)+\Phi(b_i)+\Phi(c_i)+\Phi(d_i)=0
        \quad (1\le i\le4).
\end{equation}
The following proposition is the geometric part of the proof.

\begin{prop}\label{project}
For fixed $D$ there are a nonzero polynomial $Q(A,x)$ in twelve
variables over $\C$ and an integer $J$, depending only on $D$, with
the following property. For every $A\in\C^8$ there are at most $J$
pairs $(x,B)\in F^{12}$ satisfying \eqref{cycles} and $Q(A,x)\ne0$.
The same assertion holds on interchanging $A$ and $B$.
\end{prop}

We prove Proposition~\ref{project} in Sections~5 and 6. Its
uniformity in $A$ is essential. A different polynomial in $x$ for
each $A$ would not suffice in the next argument.

\begin{lemma}\label{slice}
Imposing a further relation $q(a,b)=0$, with $q$ any nonzero
polynomial of degree at most $L$, bounds the restricted sum in
\eqref{entry} by $O_L(h_{uv}^2)$.
\end{lemma}
\begin{proof}
At most $L$ values of $a$ have $q(a,\cdot)$ identically zero.
Similarly there are at most $L$ exceptional values of $b$.
Away from these rows and columns, each value of either variable
occurs in at most $2L$ completions, by the two-entry multiplicity
bound. Thus $\sum w_a w_b\le 2L$ by Cauchy--Schwarz, and
$w_cw_d\le h_{uv}^2$. In a single exceptional row fix $a$ and
use $\sum w_bw_c\le2$, since fixing $b$ or $c$ leaves at most two
completions. Use $w_aw_d\le h_{uv}^2$ there. The exceptional columns
are symmetric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{field} assuming Proposition~\ref{project}]
Expand $\tr(H^4)$ using \eqref{entry}. This counts configurations
\eqref{cycles} with the four admissibility and weight restrictions
from \eqref{entry}. The weight is $W(A)W(B)$, where
$W(A)=\prod_i w_{a_i}w_{b_i}$ and likewise for $W(B)$. The four
variables $x_i$ are unweighted.

For $Q(A,x)Q(B,x)\ne0$, the sum of $W(A)^2$ over the configurations
is at most $J(\sum w_u^2)^8=J$. The same holds for $W(B)^2$, so
the contribution is at most $J$ by Cauchy--Schwarz.

It suffices by symmetry to bound the contribution from $Q(A,x)=0$.
Choose a monomial in the eight entries of $A$ whose coefficient
$C(x)$ is a nonzero polynomial. Put $L=\max(1,\deg Q)$.

\smallskip
\noindent\textit{Case 1.} Suppose $C(x)=0$. At any such $x$ there is
a partial derivative $R$ of $C$, possibly $C$ itself, with
$R(x)=0$ and $\partial_iR(x)\ne0$ for some $i$. Indeed take a
derivative of minimum order nonzero at $x$ and undo one differentiation.
There are boundedly many choices for $(R,i)$. For each choice, fixing
the other three entries leaves at most $L$ values of $x_i$. Taking
$i=1$ for instance, Lemma~\ref{cap} gives
$H_{x_4x_1}H_{x_1x_2}\ll_D w_{x_4}w_{x_2}$. The contribution is
therefore
\[
 \ll_{D,L}\sum_{x_2,x_3,x_4} w_{x_2}H_{x_2x_3}H_{x_3x_4}w_{x_4}
       = w^{\mathsf T}H^2w\le E^2
\]
up to the indicated constant, by Lemma~\ref{lower} and nonnegativity.

\smallskip
\noindent\textit{Case 2.} Suppose $C(x)\ne0$. Fix $x$ and write
$R_0=Q(A,x)$. For $i=1,\ldots,4$, take in $R_{i-1}$ the coefficient
of the chosen monomial's factor in $(a_i,b_i)$ and call it $R_i$.
At the configuration $R_0=0$ and $R_4=C(x)\ne0$. Hence some $i$
has $R_{i-1}=0$ and $R_i\ne0$. For each such choice fix the other
three edges. The latter condition is independent of the $i$th edge
and ensures that the former is a nonzero polynomial equation in
$(a_i,b_i)$. By Lemma~\ref{slice} the sum on this edge is
$O_L(h_{x_ix_{i+1}}^2)\ll_L w_{x_i}w_{x_{i+1}}$. Summing over the
other edges and $x$ bounds the contribution by
$O_L(w^{\mathsf T}H^3w)=O_L(E^3)$.

Combining the bounds, for $E\ge30$ we obtain
\begin{equation}\label{close}
             (E/30)^4\le\tr(H^4)\ll_D 1+E^2+E^3 .
\end{equation}
This gives the required uniform bound.
\end{proof}

\section{Regular forms on the four-cycle cover}

Fix $A$ and set $s_i=-a_i-b_i$, $t_i=-a_i^3-b_i^3$. For the moment
take $(s_i,t_i)_{i=1}^4$ as independent parameters. They vary
dominantly with $A$, since the Jacobian on each pair is
$3(b_i^2-a_i^2)$. For each edge put
\begin{equation}\label{forms}
\begin{aligned}
 U_i&=x_i+x_{i+1},\qquad V_i=x_i-x_{i+1},\qquad L_i=s_i-U_i,\\
 G_i&=4(t_i-x_i^3-x_{i+1}^3)-L_i^3\\
    &=4t_i-s_i^3+3s_i^2U_i-3s_iU_i^2-3U_iV_i^2 .
\end{aligned}
\end{equation}
The equations \eqref{cycles} imply
\[
      c_i+d_i=L_i,\qquad
      \delta_i=L_i(c_i-d_i),\qquad 3\delta_i^2=L_iG_i .
\]
Conversely, where all $L_i$ are nonzero one recovers $c_i,d_i$
from $x$ and the $\delta_i$. Thus away from $\prod_i L_iG_i=0$
these equations give a finite \'etale cover of the $x$-space there.

\begin{lemma}\label{formslemma}
For parameters in a nonempty Zariski open set, let $W$ be any smooth
irreducible complex variety with algebraically independent rational
functions $x_1,\ldots,x_4$ and rational functions $\delta_i$ satisfying
$3\delta_i^2=L_iG_i$. Then
\[
   \omega=\frac{\dd x_1\wedge\dd x_2\wedge\dd x_3\wedge\dd x_4}
                   {\delta_1\delta_2\delta_3\delta_4}
\]
is a nonzero regular four-form on $W$. Its products with all
polynomials of degree at most two in $x$ are regular as well.
\end{lemma}

\begin{proof}
Require $s_i\ne0$ for all $i$. For each subset of vertices $R$ take
any subcollection of the $L_i,G_i$ on edges internal to $R$.
Require that their gradients in the variables $x_R$ be independent
at all common zeros in $\A^R$. Empty intersections are allowed.
These finitely many conditions hold for general parameters.
Indeed the incidence variety is smooth by the triangular parameter
minor using $s_i$ for each selected $L_i$ and $t_i$ for each selected
$G_i$. Generic smoothness of its projection to parameter space gives
the assertion, discarding also the closures of nondominant images.
The gradient conditions hold over all field extensions of $\C$.

\smallskip
\noindent\textit{Divisorial estimates.}
At the generic point of a prime divisor of $W$ let $v$ be the normalized
valuation and $\pi$ a uniformizer. For forms we measure order as the
minimum order of the coefficients in a local basis of the locally
free sheaf $\Omega^4_{W/\C}$. Set
\[
 p_i=\max(0,-v(x_i)),\quad M=\max_i p_i,\quad
 m_i=\max(p_i,p_{i+1}),\quad \ell_i=2m_i+v(\delta_i).
\]
We have $\ell_i\ge0$ since $v(L_i)\ge-m_i$ and $v(G_i)\ge-3m_i$.
For four nonzero rational functions one has
\begin{equation}\label{log}
    v(\dd f_1\wedge\cdots\wedge\dd f_4)
                        \ \ge\ \sum_i v(f_i)-1 .
\end{equation}
Indeed, writing $f=\pi^n u$ with $u$ a unit, the differential
$\pi^{-n}\dd f=\dd u+nu\,\dd\pi/\pi$ contributes a logarithmic
factor at most once in the wedge. When changing from $x$ to rational
functions of $x$, we subtract the order of the Jacobian determinant.
Indeed $\bigwedge_i\dd f_i=\det(\partial f_i/\partial x_j)
\bigwedge_i\dd x_i$ by the chain rule, also when $\dim W>4$.

Take $R=\{i:p_i=0\}$. For edges with $m_i=0$, use all $L_i,G_i$ of
positive order as part of the new coordinates on this block. Complete
them by some of the $x_j$ in $R$. The Jacobian of this block is a
unit by the gradient condition at the residue point. These coordinates
have total order at least $2\sum_{m_i=0}\ell_i$.

\smallskip
\noindent\textit{One edge with a pole.}
Drop subscripts and write $x,y$ for the endpoints, $m>0$ for the
larger pole order. If both $U,V$ have order $-m$, then
$v(L)=-m$ and $v(G)=-3m$, so $\ell=0$. This includes all unequal
pole orders. In the remaining cases both endpoints have pole order
$m$. We exhibit a rational function $f(x,y)$ such that for either
endpoint $z=x,y$ the gain in \eqref{log} from replacing $z$ by $f$
satisfies
\begin{equation}\label{gain}
 \gamma_z=m+v(f)-v(\partial_z f)
            \ \ge\ \ell+\max(0,\ell-m).
\end{equation}
Put $c_0=4t-s^3$.

If $v(U)>-m$ then $v(V)=-m$. For $-m<v(U)<0$ the last term in
\eqref{forms} dominates in $G$, and $\ell=m+v(U)$. Take $f=U$.
For $v(U)\ge0$ both $L$ and
\[
      J=G/V^2=-3U+(c_0+3s^2U-3sU^2)/V^2
\]
are integral. They cannot both vanish in the residue field because
$s\ne0$. Each has unit derivative in either endpoint.
With $r=\max(v(L),v(J))$ we have $\ell=m+r/2$. Take the function
of larger order, breaking ties arbitrarily. It gives $\gamma_z=m+r$.

If $v(V)>-m$ then $v(U)=-m$. Set $h=m+v(V)>0$.
For $2h<m$ the term $-3UV^2$ dominates and $\ell=h$.
For $2h>m$ the term $-3sU^2$ dominates and $\ell=m/2$.
In both cases $f=V$ gives $\gamma_z=h$. For $2h=m$ take
\[
     f=G/U^2=-3s-3V^2/U+3s^2/U+c_0/U^2 .
\]
Now $r=v(f)\ge0$ and $\ell=m/2+r/2$. The unique leading terms
in the two partial derivatives are $-6V/U$ and $6V/U$ respectively,
of order $m/2$. Hence $\gamma_z=m/2+r$, proving \eqref{gain}.

\smallskip
\noindent\textit{Combining the changes of variables.}
Keep each edge with $m_i>0$ and $\ell_i>0$. If all four are kept,
delete one with minimum $\ell_i$. The resulting graph is a forest
on vertices with poles. Root each component and keep the root
coordinate. Replace each child coordinate by the function of its
incoming edge from \eqref{gain}. In parent-first order the Jacobian
is triangular, so all these gains add. Isolated pole coordinates are
unchanged. This block and the finite block use disjoint vertices.

Before these gains, the lower bound for $v(\omega)$ from \eqref{log},
using order zero as a baseline for the finite coordinates, is
\[
 B_0-1-\sum_i\ell_i,\qquad
 B_0=2\sum_i m_i-\sum_i p_i
    =\sum_i p_i+\sum_i|p_i-p_{i+1}|.
\]
The finite block restores $2\sum_{m_i=0}\ell_i$. Each retained edge
restores at least $\ell_i$. If an edge was deleted, all $p_i=M>0$,
and $B_0=4M$. Writing $a$ for the deleted minimum, the net loss
after the extra gains in \eqref{gain} is at most
\[
                  a-3\max(0,a-M)\le M .
\]
If no deletion occurred, $B_0\ge3M$ since for $b=\min_i p_i$ the
two sums in $B_0$ are at least $M+3b$ and $2(M-b)$ respectively.
Thus for $M>0$ one has $v(\omega)\ge3M-1\ge2M$.

If $M=0$ the bound is $\sum_i\ell_i-1$, nonnegative unless all
$\ell_i=0$, since each $\delta_i$ has integral order. In that last
case all coordinates are regular and the denominator is a unit.
For $\deg P\le2$ we have $v(P(x))\ge-2M$. Hence all the indicated
forms are regular in codimension one, which suffices on a smooth
variety. Algebraic independence in characteristic zero gives
$\omega\ne0$.
\end{proof}

\section{One polynomial for all fibers}

\begin{proof}[Proof of Proposition~\ref{project}]
Let $X_A$ be the closed affine set in twelve coordinates $(x,B)$
defined by \eqref{cycles}. Use Arithmetic input~\ref{lang} with
$\sigma=\max(D,12)$ and put $J=B(\sigma)$, where $B(\cdot)$ denotes
the bound in that input. Choose a nonempty open set $S$ of anchors
$A\in\A^8$ for which Lemma~\ref{formslemma} applies. We work over
$\C$ with reduced varieties.

Consider all $A\in S$ and positive-dimensional irreducible closed
$Z\subset X_A$ cut out in $\A^{12}$ in degree at most $J$ and
failing (T). We claim that the pairs $(A,x)$ coming from all these
$Z$ are contained in a proper closed subset of $\A^{12}_{A,x}$.

Let $\mathcal M$ be the affine space of lists of
$\binom{J+12}{12}$ polynomials in $(x,B)$ of degree at most $J$.
A basis of the span of defining polynomials, padded with zeros,
suffices to give such a list for each $Z$. Mark $p=(A,\mathbf f)$
in $S\times\mathcal M$ whenever the common zero set of the list is
one of the indicated $Z_p$. In $(S\times\mathcal M)\times\A^{12}$
take the closure $I$ of the set of actual incidences $(p,x,B)$ with
$p$ marked and $(x,B)\in Z_p$. At each marked $p$ the reduced fiber
of $I$ is exactly $Z_p$, since the list equations hold throughout the
closure. The equations \eqref{cycles} hold there as well.

If the claim fails, some irreducible component $I_0$ dominates
$\A^{12}_{A,x}$. Let $P$ be the closure of its image in
$S\times\mathcal M$. It dominates $S$. Close $I_0$ in
$P\times\PP^{12}$ and resolve this closure by a projective birational morphism \cite{Hir},
obtaining $\pi:Y\to P$. Restrict to the smooth locus of $P$.
By generic smoothness in characteristic
zero \cite[III, Corollary 10.7]{Har}, after shrinking $P$ both
$\pi$ and $P\to S$ are smooth. The fibers of $\pi$ are projective.

Choose a common open chart of $Y$ and $I_0$ disjoint from the other
components of $I$, with $\prod_i L_iG_i\ne0$ and with the differential
of $(A,x)$ of rank twelve. All these are dense open conditions by
dominance and separability. This chart is open in $I$, hence contains
an actual incidence, with lift $y\in Y$ over a marked $p$. This
uses no constructibility assertion about the set of marked parameters.

Let $V$ be the component through $y$ of $Y_p$ and $W$ the component
through $y$ of the fiber of $Y\to S$ over $A$. They are smooth and
$V\subset W$. The component $V$ is open and closed in $Y_p$.
The common chart therefore identifies a nonempty open part of $V$
with an open subset of $(I_p)_{\rm red}=Z_p$. This subset is dense
by irreducibility. Hence $V$ is a smooth projective birational model
of $Z_p$, of dimension $q>0$. On $W$ the differential of $x$ has rank
four at $y$, since any vector $(0,\dot x)$ lifts by the rank-twelve
condition. On $V$ it has rank $q$ there, since $Z_p\subset X_A$ and
the projection of $X_A$ to $x$ is \'etale on the chart. In particular
$x_1,\ldots,x_4$ are algebraically independent on $W$. Equations
\eqref{cycles} supply the required square roots as rational functions
on $W$. By Lemma~\ref{formslemma}, $\omega$ and $x_i\omega$ extend
as regular four-forms over all of $W$.

Write $P_A$ for the fiber of $P\to S$. Along $V$ there is an exact
sequence
\[
  0\longrightarrow T_V\longrightarrow T_W|_V
  \longrightarrow T_pP_A\otimes\OO_V\longrightarrow0 .
\]
At $y$ choose $4-q$ vectors of $T_yW$ whose images under $\dd x$
complement $\dd x(T_yV)$ in $\C^4$. Project them to $T_pP_A$ and
lift the resulting constant sections locally along $V$. Insert these
lifts into the first $4-q$ slots of $\omega$ and restrict the last
$q$ slots to $T_V$. This is independent of the lifts, since every
difference term contains $q+1$ tangent vectors to $V$. We obtain a
regular top form $\eta$ on $V$ nonzero at $y$. The same construction
on $x_i\omega$ gives regular forms equal to $x_i\eta$ on the chart.
By the rank on $V$, some $q$ of the $x_i$ form a transcendence basis
of $\C(V)$. This proves (T), a contradiction.

Choose a nonzero polynomial vanishing on the proper closed subset in
the claim and multiply it by a nonzero polynomial in $A$ vanishing
off $S$. This gives $Q(A,x)$. Where it is nonzero, only the at most
$J$ zero-dimensional members of the arithmetic cover can contribute.
The polynomial was chosen using all eligible complex $Z$ for this
bound $J$, so it works for every allowed $F$. Interchanging the two
pairs on each edge gives the other projection. This completes the
proof of Proposition~\ref{project} and hence of both theorems.
\end{proof}

\section{Cubic polynomials and sumsets}

\begin{cor}\label{mixed}
For $j=1,2,3$ let $\Psi_j(u)=(l_j(u),P_j(u))$ with complex
polynomials of degrees one and three respectively. For finitely
supported complex $g_j$ on $F$,
\[
 \sum_{\lambda\in\C^2}
 \left|\sum_{\substack{u_1,u_2,u_3\in F\\\sum_j\Psi_j(u_j)=\lambda}}
             \prod_{j=1}^3g_j(u_j)\right|^2
 \ll_D \prod_{j=1}^3\|g_j\|_2^2 .
\]
In particular finite sets $S_j\subset F$ satisfy
\[
    |\Psi_1(S_1)+\Psi_2(S_2)+\Psi_3(S_3)|
                   \gg_D |S_1||S_2||S_3|.
\]
\end{cor}
\begin{proof}
First take all three maps equal and the weights equal. Write
$P(u)=a u^3+b u^2+c u+d$ and $h=b/(3a)$. Equality of two triple
sums of the first coordinate forces equality of the sums of the
variables. Thus the other condition is equality of sums of
$(u+h)^3$. For $h\in F$, translate the support and use
Theorem~\ref{field}. Otherwise the differences of the cube and
square sums are both zero, since they lie in $F$ and their linear
combination with coefficients $1,3h$ vanishes. The first three power
sums determine the unordered triple by Newton's identities, so the
bound follows from multiplicity at most six.

For the general case the finitely many frequencies involved generate
a finitely generated torsion-free abelian group, isomorphic to
$\Z^r$ for some $r$. On its dual torus form the three Fourier sums
with coefficients $g_j$ at the frequencies $\Psi_j(u)$. Parseval
identifies the left side with the squared $L^2$ norm of their product.
Apply H\"older with the three $L^6$ norms just bounded. The last
assertion follows by Cauchy--Schwarz with indicator weights.
\end{proof}

\section{Why the exceptional rows matter}

We record a limitation of an unweighted version of the argument for
Lemma~\ref{cap}. For a fixed pair of centers over $\Q$, the simple
graph used in that proof can contain $K_{2,k}$ for arbitrarily
large $k$, even when the same two left vertices are used for all $k$.

Take $u=v=4$ and the left vertices $a=-5,4$. The two targets for
the remaining triple are $(-3h,-3h^3)$ with $h=1,4$ respectively.
Both vertices satisfy the exceptional condition $9B=A^3$ of
Lemma~\ref{cap}. The corresponding quartics are
\[
       f_a(y)=(y+h)^2(y+3h)(y-5h).
\]
We show that there are infinitely many common rational values of $y$
for which
\[
        r_1^2=(y+3)(y-5),\qquad r_4^2=(y+12)(y-20).
\]
Set $X=1656/(y+3)$ and $Y=1656r_1r_4/(y+3)^2$. The product
equation gives the elliptic curve
\[
     Y^2=(X-207)(X+184)(X-72).
\]
The point $R=(-920/9,56672/27)$ comes from
$(y,r_1,r_4)=(-96/5,99/5,84/5)$. In coordinates
$U=9X-285$, $V=27Y$ the equation is
$V^2=U^3-3194667U+1111831974$.
The tangent slope in the original coordinates is $263/77$, giving
$U(2R)=14911411/5929$. Thus $R$ has infinite order by the
Nagell--Lutz theorem \cite[Theorem 3.2.6(i), p.~51]{Nek}.

For the three intersections of a nonvertical line $Y=l(X)$ with
this curve, counted with multiplicity, one has
$\prod_{j=1}^3(X_j-207)=l(207)^2$ by substitution. Applying this to
$nR,R,-(n+1)R$ shows that $X(Q)-207$ has the same square class as
$X(R)-207$ for every positive odd multiple $Q$ of $R$. None of these
multiples has order two. Since $(207-X(R))/207=(11/9)^2$,
\[
           (y+3)(y-5)=(y+3)^2(207-X(Q))/207
\]
is a rational square, and the product equation recovers the second
square. The $X(Q)$ are distinct. We omit the finitely many values at
which a denominator or either square vanishes.

For each $h$ recover the last pair from
$c+d=-3h-y$ and $c-d=(y+h)r_h/(-3h-y)$.
No two members of the triple can cancel, since $-3h^3\ne(-3h)^3$.
If a triple entry cancels a fixed entry, that triple entry is fixed
and there are at most two completions. Removing these finitely many
possibilities yields infinitely many admissible common neighbors.
Take any finite selection, adjoin all labels and their negatives to
the support and give them equal weights. Clearing denominators gives
integer examples as well. The two exceptional rows have small
$\mu$-mass in Lemma~\ref{cap}, regardless of their number of common
neighbors.

\smallskip
\noindent\textit{Related arguments.}
The passage from a moving family to a single exceptional polynomial
in Section~6 is related to the argument in \cite{ER}. For a related
contraction see \cite[\S3]{CZ}. We have included the proof for the present
cover without an effective bound on the degree of the polynomial.

\smallskip
\noindent\textit{AI assistance.}
OpenAI's Codex was used extensively to develop the proof, write the
paper, search the literature and check the arguments. Separate
AI-assisted reviews examined the arithmetic input, the four-cycle
cover and the weighted count. The deductions in this paper have
not been formally verified or independently refereed.

\end{document}